\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hmargin=1.1in,vmargin=1.0in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={Choosing the Green Chern number with two local composite probes},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Local composite probes in gapped fermion systems},pdfkeywords={Green functions, Chern insulators, local fermion algebras, composite operators, spectral filtering, Lieb-Robinson bounds}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\Ch}{\mathop{\rm Ch}\nolimits}
\newcommand{\diag}{\mathop{\rm diag}\nolimits}
\newcommand{\Tr}{\mathop{\rm tr}\nolimits}

\newcommand{\pos}{\mathcal E_+}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\title{Choosing the Green Chern number\\with two local composite probes}
\author{\byline\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The matrix Green function depends on which local operators are measured. How much can its Chern number change if every canonical electron remains in the matrix? For every finite-range, gapped two-band free insulator in two dimensions with one occupied band of nonzero Chern number, two additional charge-minus-one probes of fermion degree at most three realize any prescribed integer. The Hamiltonian, its Hall response and the entire canonical Green block stay fixed. An atomic insulator gives an exact example in which the topology resides in the spectral weights at two fixed excitation energies. In the Chern insulator, antisymmetrized three-excitation amplitudes yield uniformly positive channel matrices without a localized band basis or spectator orbitals. For a translation-invariant lattice with finite-range interactions and a unique gapped ground state, we instead assume a uniform charge gap, natural occupations bounded away from zero and one, and regular thermodynamic Green functions. A bounded energy filter and a momentum-uniform locality estimate then give a finite-support completion with trivial positive bundle. In two dimensions two companions suffice to erase any initially defined nonzero Green Chern number in this class. One cannot change it with a single companion. All constructions have positive anticommutator Gram matrix and exclude zeros at finite imaginary frequency.
\end{abstract}

\section{The observable being changed}
Suppose electrons cannot hop between cells. The energies required to reach a local excited state are then independent of momentum. Nevertheless, a probe that adds an electron to one translated three-defect state and removes one from another can have momentum-dependent \emph{weights} at two flat energies. Its zero-frequency Green function subtracts the addition weight from the removal weight, each divided by the excitation energy. For a pair of probes these weights are matrices. Their difference can have a topologically nontrivial eigenline even though no defect moves. Section~\ref{sec:atom} makes this observation exact for every integer Chern number.

The issue is sharper in a free Chern insulator. For its canonical field vector $c$, the positive space of $G_c(0,k)=-h(k)^{-1}$ is the physical occupied band. Keeping the Hamiltonian and even this whole matrix as a principal block might seem to constrain the Chern number of a larger matrix. There is indeed a constraint if just one row and column are added. There is none on the integer if two are added by suitably chosen local operators. By a \emph{probe} we mean a translate of an operator in the original local fermion algebra, used as an entry of a correlation matrix. It need not satisfy the canonical anticommutation relations (CAR) with the other entries. We do not insert auxiliary orbitals.

\newpage
\begin{theorem}[Two cubic probes]\label{th:free}
Let $h(k)$ be a Hermitian two-orbital finite-range Bloch Hamiltonian on $\ZZ^2$. Set the chemical potential to zero and assume its bands satisfy
\[
 -W\le E_-(k)\le-\gamma<0<\gamma\le E_+(k)\le W .
\]
Let $C\ne0$ be the Chern number of the occupied band. For every $T\in\ZZ$ there are two translation-covariant, finite-support operators $d_1,d_2$ per cell, of charge $-1$ and degree at most three in the original fermion operators, such that the Green matrix of $(c_1,c_2,d_1,d_2)$ in the original Slater ground state has Chern number $T$. Its Gram matrix is uniformly positive, and its Green matrix is invertible for every finite imaginary frequency and momentum. If $T\ne C$, both the count of added probes and the maximum degree are minimal.
\end{theorem}

The occupied-band projector has rank one at every momentum. Each occupied direction has no addition weight, and each empty direction has no removal weight. Filtering the two canonical channels cannot turn either weight matrix into a full-rank matrix. Instead, the proof uses two particles and one hole for addition, and two holes and one particle for removal. Fixing their \emph{total} momentum still leaves two internal momenta free. We show that the antisymmetrized spectral weights span both orbital directions uniformly in the external momentum. After normalization they can be mixed as in the atomic example. Neither this construction nor its finite-range approximation changes $G_c$ or the quantized Hall response.

For interacting systems the alternative hypothesis that every natural occupation stays in $[\delta,1-\delta]$, $\delta>0$, gives enough weight in both elementary channels. Theorem~\ref{th:faith} then constructs one finite-support companion per orbital, even if $G_c(0,k)$ is singular. Its new positive subspace forms a trivial complex bundle. If the canonical Chern number already exists and is nonzero, Theorem~\ref{th:two} compresses those companions to just two on $\TT^2$. The support is fixed before the thermodynamic limit, and can be large. No general statement about rank-deficient interacting ground states is needed for Theorem~\ref{th:free}.

\paragraph{Context.}
The reduction of a Green winding to a zero-frequency spectral subspace is due to Wang and Zhang~\cite{WZ}; Section~\ref{sec:green} checks the Gram metric for our noncanonical fields. A relation between Green zeros and topology is already established~\cite{Gur}. In particular, a winding need not exhaust a Hall-response formula~\cite{PSG}, and an exactly solvable local fractionalized model separates topological zeros from quantized transport~\cite{Boll}. Auxiliary one-particle pole expansions realize projected resolvents~\cite{Aux}, without requiring actual local fields in the original Fock space. Closely related interpolating-field proposals add composites to remove kinematical zeros~\cite{GS}. Holon and doublon Green matrices give a model-specific resolution of projected electron channels~\cite{PPB}, and distinct many-body phases can share single-particle Green topology~\cite{PG}. Short-range coefficients and topological correlation eigenspaces also occur in dissipative preparation~\cite{BZD}. Here the dynamics, state and canonical matrix are all fixed. The questions are which enlargements can be realized by operators in that same system, with strictly finite support, and how many operators are necessary. We neither infer a bound-state pole nor impose a massless asymptotic completeness condition.

\section{Spectral forms and uniform control}\label{sec:green}
Use the Fourier convention $F_j(k)=|\Lambda|^{-1/2}\sum_x e^{-\ii k\cdot x}F_{x,j}$ on a periodic torus $\Lambda$. The thermodynamic Brillouin torus is $\TT^d=(\mathbb R/2\pi\mathbb Z)^d$. Charge refers to the commutator with the particle number. Energies are relative to the ground energy of the grand-canonical Hamiltonian, including the chosen chemical potential. For a charge-minus-one column $F$, put $u_j=F_j(k)^\dagger\Omega$, $v_j=F_j(k)\Omega$. Let $\Pi(\mathrm dE)$ be the spectral measure of the excitation Hamiltonian. With the inner product linear in its second entry the matrix measures are
\[
 (\mathrm dA_+)_{ij}=\langle u_i,\Pi(\mathrm dE)u_j\rangle,\qquad
 (\mathrm dA_-)_{ij}=\langle v_j,\Pi(\mathrm dE)v_i\rangle .
\]
Both are positive Hermitian measures. The transpose in the second expression ensures covariance $G_{MF}=M G_F M^\dagger$ for a mixing matrix at fixed $k$. Suppressing $k$ where convenient, write
\begin{align}
 G_F(z)&=\int_{\gamma}^\infty\frac{\mathrm dA_+(E)}{z-E}
                 +\int_{\gamma}^\infty\frac{\mathrm dA_-(E)}{z+E},\label{eq:leh}\\
 S_F&=\int (\mathrm dA_++\mathrm dA_-),\qquad
 (S_F)_{ij}=\langle\{F_i,F_j^\dagger\}\rangle .\label{eq:gram}
\end{align}
The same formulas hold for limiting spectral measures. For the elementary column $S_c=I$ and $\int\mathrm dA_-=n(k)$ is the one-body density matrix.

For a continuous, invertible Hermitian family $g(k)$ let $\pos(g)$ be its positive spectral bundle. In two dimensions write $\Ch(g)$ for its Chern integer. With projector $P$ onto $\pos(g)$ we use the orientation
\begin{equation}\label{eq:chern}
 \Ch(g)=\frac{1}{2\pi\ii}\int_{\TT^2}\Tr\bigl(P[\partial_x P,\partial_y P]\bigr)\,\mathrm dk_x\,\mathrm dk_y .
\end{equation}
This formula uses the coordinate (not probability) measure. The continuous-bundle definition does not require a differentiable frame. By Green Chern number we mean $\Ch(G_F(0))$. For a canonical free system the positive projector is the occupied projector.

\begin{lemma}[Causal reduction]\label{lem:causal}
For a regular gapped family~\eqref{eq:leh} with positive definite $S_F(k)$, a finite imaginary-axis zero can occur only at $\omega=0$. In two dimensions, if $G_F(0,k)$ is everywhere invertible then, after normalization of its high-frequency Gram matrix, the imaginary-frequency Green winding is the Chern number~\eqref{eq:chern} with the corresponding orientation.
\end{lemma}
\begin{proof}
Combine the two measures into a positive measure $\mathrm d\Sigma$ supported on $(-\infty,-\gamma]\cup[\gamma,\infty)$. Then
\[
 \operatorname{Im}G_F(\ii\omega,k)=-\omega\int\frac{\mathrm d\Sigma(e,k)}{\omega^2+e^2}.
\]
The quadratic form inside is strictly positive on a nonzero vector because its scalar integrand is positive and its total spectral mass is positive. Thus the matrix is invertible away from zero frequency. Strictness also survives regular thermodynamic limits of finite probes. If $S_F\ge sI$ and $\int |e|\,\mathrm d\Sigma\le MI$, at least $s/2$ of the weight in every unit direction lies at $|e|\le 2M/s$. The integral is therefore bounded below by $sI/[2(\omega^2+(2M/s)^2)]$. The charge gap excludes imaginary-axis poles. Whitening gives $\widehat G=S_F^{-1/2}G_FS_F^{-1/2}$ with canonical $1/(\ii\omega)$ leading term. Continuous positive congruence does not change the zero-frequency bundle class: conjugate along the positive matrices $S_F^{-t/2}$, $0\le t\le1$. The high-frequency limit is uniform, for instance when the spectral first absolute moments are bounded, by $|\ii\omega/(\ii\omega-e)-1|\le |e|/|\omega|$. Such a bound for any fixed family of local fields follows by the commutator argument in Section~\ref{sec:interact}.

The linear interpolation from $\widehat G(\ii\omega)$ to $(\ii\omega+\widehat G(0)^{-1})^{-1}$ is invertible: the terms agree at zero, have the same high-frequency normalization, and off zero both imaginary parts have the same strict sign. The endpoint is a free resolvent with occupied subspace $\pos(\widehat G(0))$. The free-resolvent winding equals its occupied Chern number~\cite[Eqs.~(12)--(13)]{WZ}, which gives the assertion. In particular this reduction makes no identification of a composite correlation function with a current response.
\end{proof}

\begin{lemma}[From local tails to momentum bounds]\label{lem:shell}
Let $O_x$ be translates of an odd operator of radius $r$. Uniformly in periodic volume and momentum,
\begin{equation}\label{eq:car}
 \norm{O(k)}\le(2z_r)^{1/2}\norm{O_0},\qquad z_r\le C_d(1+r)^d .
\end{equation}
Here $z_r$ bounds the number of translates with support meeting the given support. If quasi-local $F$ has successively supported approximants $F^{(r)}$ and $b_r=\sup_\Lambda\norm{F^{(r)}_0-F^{(r-1)}_0}$ obeys $\sum_r (1+r)^{d/2}b_r<\infty$, its momentum-space tail beyond $R$ is bounded by $\sqrt{2C_d}\sum_{r>R}(1+r)^{d/2}b_r$.
\end{lemma}
\begin{proof}
$O(k)^\dagger O(k)\le\{O(k),O(k)^\dagger\}$. In the double Fourier sum for the anticommutator all disjoint pairs vanish as operators, by graded locality. The others have norm at most $2\norm{O_0}^2$. There are at most $|\Lambda|z_r$ such ordered pairs, and the Fourier normalization divides this bound by $|\Lambda|$. The second assertion follows by telescoping and the triangle inequality. On a torus the final ball may already cover every site, which only terminates the sum earlier.
\end{proof}

We will repeatedly use the stability of the two forms~\eqref{eq:leh}--\eqref{eq:gram}. If each Fourier field in a fixed list has norm at most $B$ and changes by at most $e$, each ground-state vector and adjoint vector changes by at most $e$. A single matrix element in each sector therefore changes by at most $(2B+e)e$ in $S_F$ and $(2B+e)e/\gamma$ in $G_F(0)$, by insertion of the charged resolvent. Multiplication by twice the list length bounds the matrix norm for both sectors together. Thus a uniform Fourier error small compared with the Gram and Green gaps preserves positivity and the spectral bundle. The same reasoning bounds the off-diagonal blocks even if a previously vanishing cross correlator reappears.

\section{An atomic realization with flat excitation energies}\label{sec:atom}
We need a convenient target matrix for a prescribed index. Write $\sigma_j$ for the Pauli matrices. For $\ell\in\ZZ$ set
\begin{align}
 h_\ell(k)&=\mathbf b_\ell(k)\cdot\boldsymbol\sigma,\label{eq:target}\\
 \mathbf b_\ell(k)&=(\sin(\ell k_x),\ \sin k_y,\ -1+\cos(\ell k_x)+\cos k_y).\label{eq:btarget}
\end{align}
This form of the two-band lattice Chern model~\cite{QWZ} is a finite Laurent polynomial in the translation phases. Since
\[
 |\mathbf b_\ell|^2=1+2(1-\cos(\ell k_x))(1-\cos k_y)\in[1,9],
\]
its eigenvalues stay outside $(-1,1)$. For the positive projector $(I+\mathbf{\hat b}\cdot\boldsymbol\sigma)/2$, substitution in~\eqref{eq:chern} gives the degree integral $(4\pi)^{-1}\int \mathbf{\hat b}\cdot(\partial_x\mathbf{\hat b}\times\partial_y\mathbf{\hat b})$. When $\ell=1$ the north pole has just the preimage $(0,0)$ with positive Jacobian. Pullback by $(k_x,k_y)\mapsto(\ell k_x,k_y)$ therefore gives $\Ch(h_\ell)=\ell$, including negative $\ell$. At $\ell=0$ the matrix is independent of $k_x$.

\begin{proposition}\label{prop:atom}
One fixed four-orbital atomic band insulator realizes every integer as the Green Chern number of its four canonical fields and two finite-support cubic probes. Its physical Hall response vanishes.
\end{proposition}
\begin{proof}
Take two filled orbitals $f_1,f_2$ and two empty orbitals $e_1,e_2$ in each cell of the Hamiltonian
\[
 H_{\rm at}=\Delta\sum_{x,i}(n_{e_i,x}-n_{f_i,x}),\qquad \Delta>0.
\]
Define columns of two operators per cell by
\[
 A_{x,i}=f_{x,i}^\dagger e_{x,2}e_{x,1},\qquad
 B_{x,i}=e_{x,i}^\dagger f_{x,2}f_{x,1}.
\]
In its product ground state $A_i\Omega=B_i^\dagger\Omega=0$. The two states $A_i^\dagger\Omega$ have two added particles and one hole, while $B_i\Omega$ have two holes and one added particle. Excited configurations for different $i$ or $x$ are orthogonal, have excitation energy $E_c=3\Delta$, and are orthogonal to all one-defect canonical states. They are eigenstates. Thus the three lists $c,A,B$ have identically vanishing cross Green matrices, and $G_A=I_2/(z-E_c)$, $G_B=I_2/(z+E_c)$.

For $\varepsilon>0$ let $M_\mp=I\mp\varepsilon h_\ell$ and use the two rows of $d=M_-A+M_+B$. Each row is a finite sum of translated on-site cubic monomials within square radius $\max(1,|\ell|)$. Direct evaluation gives
\begin{align}
 G_d(z,k)&=\frac{M_-^2}{z-E_c}+\frac{M_+^2}{z+E_c},\nonumber\\
 G_d(0,k)&=\frac{4\varepsilon}{E_c}h_\ell(k),\qquad
 S_d(k)=2\bigl(1+\varepsilon^2|\mathbf b_\ell(k)|^2\bigr)I_2 .
 \label{eq:flat}
\end{align}
The full $G(0)$ is block diagonal. The canonical block contributes the constant filled subspace, whereas $G_d(0)$ contributes $\ell$. The full Gram has blocks $I_4$ and $S_d$, both uniformly positive, so Lemma~\ref{lem:causal} applies. The product ground state and its Hall response have not changed.
\end{proof}
For $0<\varepsilon<1/3$, both pole weights in each eigenchannel are positive. If $\lambda$ is the eigenvalue of $h_\ell$, the scalar Green zero in~\eqref{eq:flat} is $z_0(\lambda)=2\varepsilon E_c\lambda/(1+\varepsilon^2\lambda^2)$. This zero disperses although the excitation energies $\pm E_c$ are fixed (Figure~\ref{fig:flat}). The restriction on $\varepsilon$ avoids cancellation at a pole; Proposition~\ref{prop:atom} does not require it. In a direct sum with a free Chern insulator, these atomic probes add $\ell$ to the canonical integer. The next construction needs no atomic sector.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/atomic-poles.pdf}
\caption{A dispersing real zero without a dispersing excitation. The curves evaluate~\eqref{eq:flat} at $\ell=1$, $\varepsilon=1/4$, $\Delta=1$ along $k_y=\pi$. (a) In the positive eigenchannel of $h_1$, the removal weight $(1+\varepsilon\lambda)^2$ grows while the addition weight $(1-\varepsilon\lambda)^2$ falls; neither vanishes. (b) For the two eigenchannels the solid curves are scalar Green zeros, not energy levels. Both channels have poles at the same two dashed lines, $\pm 3\Delta$. This slice illustrates the spectral mechanism, not the two-dimensional Chern number.}\label{fig:flat}
\end{figure}

\section{Two probes built from a Chern insulator itself}\label{sec:unstack}
Let $P_\pm(k)$ denote the spectral projectors of $h(k)$ in Theorem~\ref{th:free}. The orbital columns
\[
 a(k)=P_+(k)c(k),\qquad b(k)=P_-(k)c(k)
\]
give $a_x\Omega=0$, $b_x^\dagger\Omega=0$ componentwise. The hopping is of finite range, so $h$ is a trigonometric polynomial. The separating energy gap gives a Riesz contour for $P_-$, valid throughout a uniform complex neighborhood of the real torus by compactness and resolvent stability. The Fourier kernels of both projectors therefore decay exponentially. These are two projected orbital fields for each rank-one band, not a choice of a periodic unit eigenvector.

Choose an orbital $\alpha\in\{1,2\}$ and a nonzero lattice vector $s$. Form two pairs of seeds
\begin{equation}\label{eq:seeds}
 A_{x,i}=b_{x,i}^\dagger a_{x,\alpha}a_{x+s,\alpha},\qquad
 B_{x,i}=a_{x,i}^\dagger b_{x,\alpha}b_{x+s,\alpha}\qquad(i=1,2).
\end{equation}
The adjoint of $A$ creates an occupied-band hole and two empty-band particles. $B$ creates two occupied-band holes followed by one empty-band particle. The opposite actions vanish. Consequently $A$ and $B$ have disjoint addition/removal channels. Both are orthogonal to canonical excitations: the quadratic Hamiltonian preserves the number of band defects, and its spectral projections have no one-to-three matrix elements. This proves $G_{cA}=G_{cB}=G_{AB}=0$ at every frequency for these untruncated seeds.

\subsection{A positive lower bound at every external momentum}
For this subsection all momentum integrals use normalized Haar measure. Write $f_\pm(p)=[P_\pm(p)]_{\alpha\alpha}$, and define the identical-particle pair weight
\begin{equation}\label{eq:pair}
 w_\pm(K)=\tfrac12\int f_\pm(p)f_\pm(K-p)
       \abs{e^{\ii (K-p)\cdot s}-e^{\ii p\cdot s}}^2\,\mathrm dp .
\end{equation}
Neither nonnegative real analytic function $f_\pm$ vanishes identically. Otherwise the fixed orbital belongs to the kernel of that projector for all momenta, forcing a constant line in a two-dimensional orbital space and hence $C=0$. Thus each $f_\pm$ is positive almost everywhere. For every fixed $K$ both translates in the integrand are positive almost everywhere. The node of the last factor is $(K-2p)\cdot s\in2\pi\ZZ$, a null set since $s\ne0$. It follows that $w_\pm(K)>0$ at \emph{each} $K$. Continuity and compactness give $m_\pm:=\min_K w_\pm(K)>0$. Also
\begin{equation}\label{eq:Pmean}
 \overline P_\pm:=\int P_\pm(q)\,\mathrm dq>0.
\end{equation}
Indeed $v^\dagger\overline P_\pm v=0$ would imply $P_\pm(q)v=0$ identically, again impossible for a nonzero fixed $v$. This is where the rank-one, two-orbital hypothesis is used.

Let $X=-G_A(0)$ and $Y=G_B(0)$. We evaluate their entries to show that their nonsingularity does not depend on any individual coefficient in a Bloch eigenvector. Write $r=k+q-p$, $u(p,r)=|e^{\ii r\cdot s}-e^{\ii p\cdot s}|^2$, and
\[
 D_+=E_+(p)+E_+(r)-E_-(q),\qquad
 D_-=-E_-(p)-E_-(r)+E_+(q).
\]
Then
\begin{align}
 X(k)&=\tfrac12\iint\frac{f_+(p)f_+(r)u(p,r)}{D_+}\,P_-(q)^{\mathsf T}\,\mathrm dp\,\mathrm dq,\label{eq:X}\\
 Y(k)&=\tfrac12\iint\frac{f_-(p)f_-(r)u(p,r)}{D_-}\,P_+(q)^{\mathsf T}\,\mathrm dp\,\mathrm dq.\label{eq:Y}
\end{align}
To verify the contractions, choose measurable unit Bloch vectors $t_\pm(q)$ solely for this calculation. In the Fourier expansion of $b_{x,i}^\dagger a_{x,\alpha}a_{x+s,\alpha}$ the coefficient for an ordered triple $(q,p,r)$ is proportional to $t_{-,i}(q)^*\,t_{+,\alpha}(p)t_{+,\alpha}(r)e^{\ii r\cdot s}$, and $p+r-q=k$. Exchanging $p,r$ reverses the sign of the Fock monomial, producing the phase difference in~\eqref{eq:pair}. On a torus the coefficient of $A_i(k)$ before antisymmetrization has normalization $|\Lambda|^{-1}$, from three inverse Fourier transforms and the normalized sum over $x$. Summing products of amplitudes over the unordered pair hence gives half the normalized ordered double sum. In the addition inner product the $i,j$ factor is $t_{-,i}(q)^*t_{-,j}(q)$, the $ij$ entry of $P_-^{\mathsf T}$. The identical calculation for $B$ exchanges the bands and uses the transposed removal inner product from~\eqref{eq:leh}, giving $P_+^{\mathsf T}$. The energy cost of each triple is precisely $D_+$ or $D_-$. This proves the displayed formulas by passing to the integral. The final integrands are smooth and gauge independent, including where a chosen eigenvector frame is not continuous.

Since $3\gamma\le D_\pm\le3W$, integration over $p$ at fixed $q$ gives the lower bounds
\begin{equation}\label{eq:gap3}
 X(k)\ \ge\ \frac{m_+}{3W}\overline P_-^{\mathsf T}>0,\qquad
 Y(k)\ \ge\ \frac{m_-}{3W}\overline P_+^{\mathsf T}>0 .
\end{equation}
Here the integrated pair weight is $w_\pm(k+q)$. Transposition preserves positivity. The averaging in~\eqref{eq:gap3} is what repairs the elementary rank defect. It does not postulate an isolated three-body pole.

Figure~\ref{fig:cubic} illustrates two steps on finite momentum meshes: positivity before normalization and the effect of cutting off the normalized mixing and projector kernels. Section~\ref{sec:checks} gives the corresponding model and parameters.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/cubic-channels.pdf}
\caption{Numerical controls for the unstacked two-band model $h_1$. (a) For each mesh, open circles show the lower bounds obtained by discrete sums in~\eqref{eq:gap3}; filled circles show the minimum eigenvalues of $X$ and $Y$ over that same mesh. (b) For Wick-ordered probes on the $17^2$ mesh, diamonds show $\max_k\norm{G_d(0,k)-h_1(k)}_{\rm F}$ at the four tested square cutoff radii. Their support bounds are $3,5,7,9$ cells, respectively; the last wraps around the finite torus. No fitted decay law or continuum cutoff follows from these points.}\label{fig:cubic}
\end{figure}

\subsection{Normalization, mixing and strict finite support}
Fix an energy unit $E_*>0$. Use the square roots of the positive Hermitian matrices in~\eqref{eq:gap3} to define
\[
 A'=(E_*X)^{-1/2}A,\qquad B'=(E_*Y)^{-1/2}B.
\]
Then $G_{A'}(0)=-I/E_*$, $G_{B'}(0)=I/E_*$. In each of these channels the total Gram dominates $3\gamma$ times the inverse-energy form, so $S_{A'},S_{B'}\ge(3\gamma/E_*)I$. Take $\ell=T-C$ and $M_\mp=I\mp\varepsilon h_\ell$ as before. For $d=M_-A'+M_+B'$ we get
\begin{align}
 G_d(0,k)&=4\varepsilon h_\ell(k)/E_* ,\nonumber\\
 S_d(k)&\ge (3\gamma/E_*)(M_-^2+M_+^2)\ge(6\gamma/E_*)I .
 \label{eq:ideal3}
\end{align}
All cross terms with $c$ still vanish. Consequently the ideal full $G(0)$ has gap at least $\zeta=\min(1/W,4\varepsilon/E_*)$, its Gram has lower bound $\sigma=\min(1,6\gamma/E_*)$, and its Chern integer is $C+(T-C)$.

The fields in~\eqref{eq:ideal3} are not yet of finite support. The denominators of~\eqref{eq:X}--\eqref{eq:Y} stay positive and all integrands and their derivatives are bounded on a product of tori. Thus $X,Y$ are smooth, and so are their inverse square roots by~\eqref{eq:gap3} and functional calculus. Each Fourier coefficient of the mixing/normalization matrices is $O_N((1+|x|)^{-N})$ for every $N$, by periodic integration by parts.

For clarity, cut off each one-body kernel and the combined mixing kernel at square radius $L$. A monomial produced this way is supported within radius $2L+|s|_\infty$ about its reference cell. The discarded one-body tails are exponentially small in $\ell^1$. The discarded outer kernel has an $\ell^1$ tail $O_N((1+L)^{-N})$ for every $N$. Each projected field has norm bounded by the sum of its kernel norms, as do its truncated versions. A telescoping difference of the three factors is therefore bounded by a constant times the sum of their tail norms. After the outer sum, whose absolute mass is bounded, the same rapid tail bound holds in \emph{local operator norm} for $d-d^{[L]}$. Successive differences have this bound as well, and are odd with support radius at most $2L+|s|_\infty$. Lemma~\ref{lem:shell} now gives
\begin{equation}\label{eq:tail3}
 \sup_{\Lambda,k}\norm{d(k)-d^{[L]}(k)}
 \le C_0\sum_{j>L}(1+2j+|s|_\infty)^{d_{\rm sp}/2}
       \norm{d_0^{[j]}-d_0^{[j-1]}}_{\rm unif}
 \longrightarrow0,\qquad d_{\rm sp}=2 .
\end{equation}
$C_0$ is uniform in volume and cutoff; the norm takes a supremum in volume. One may periodize the infinite coefficients on each torus; the tail bound survives periodization by the triangle inequality. For those ideal periodizations the full torus spectral forms converge uniformly to the continuum ones: use the expression~\eqref{eq:X}--\eqref{eq:Y} and its Gram analogue without denominators. Their periodic Riemann sums converge uniformly in the parameter $k$ by uniform continuity. Hence the continuum normalization need not whiten each finite torus exactly.

Choose a single finite $L$ to make the errors from~\eqref{eq:tail3} in both full matrices smaller than a quarter of $\zeta$ and $\sigma$, respectively, by Section~\ref{sec:green}. The continuum matrices retain their gaps, and on sufficiently large tori the ideal-to-limit errors fit in another quarter. Straight-line interpolation to the ideal full $G(0)$ keeps the continuum positive bundle in its original class. Lemma~\ref{lem:causal} excludes other zeros. Truncation may leave linear contractions of the raw cubic expressions with $c$, but the same full-matrix bound already includes them. Wick ordering is optional and only subtracts linear terms on that support. We have obtained actual degree-at-most-three, finite-support fields made from the two original orbitals.

Finally, linear same-charge probes have the form $L(k)c(k)$. Set $V=(I\;\;L^\dagger)^\dagger$. The enlarged Gram $VV^\dagger$ has rank two. Charge $-1$ requires odd degree, hence at least three for an independent extension. Proposition~\ref{prop:one} proves the one-field obstruction.

\section{A finite-support completion at faithful density}\label{sec:interact}
The three-defect decomposition used above does not survive an arbitrary interaction. Here we separate the addition and removal amplitudes of the canonical fields themselves. To do so one must control \emph{inverse-energy} weights, not just total weights, in a thermodynamic limit.

\begin{theorem}[Faithful density]\label{th:faith}
Consider a translation-invariant fermion lattice on $\ZZ^d$ with $m$ canonical modes per cell and an even, $U(1)$-invariant finite-range interaction of uniformly bounded local interaction norm. Use a charge-invariant local decomposition, and put the chemical potential inside the charge gap. Assume a unique gapped ground state, a uniform energy gap $\gamma>0$ from the ground energy to the entire sectors one charge above and below it on all sufficiently large periodic tori, and
\begin{equation}\label{eq:faith}
 \delta I\le n(k)\le(1-\delta)I\quad(\delta>0)
\end{equation}
uniformly in those volumes and momenta. Assume a regular thermodynamic limit for each fixed local probe family. Along convergent finite-volume momenta the Gram and Green matrices at each finite imaginary frequency converge to the corresponding fibers of~\eqref{eq:leh}--\eqref{eq:gram}, continuous in momentum. A differential winding formula additionally requires its usual smoothness. Convergence at zero frequency alone does not determine the other fibers. Then $m$ additional charge-minus-one operators per cell, supported in a ball of one fixed finite radius $R$, give a uniformly positive Gram, an invertible Green matrix for every finite imaginary frequency and a trivial complex positive bundle of rank $m$ at zero frequency. The canonical fields are retained exactly. No bound on the polynomial degree other than finite locality is asserted.
\end{theorem}

\subsection{Quantitative channel separation}
Write $\mathrm dA_\pm$ for the elementary measures and set
\[
 P=\int\mathrm dA_+/E,\qquad Q=\int\mathrm dA_-/E.
\]
A charge gap gives $P,Q\le I/\gamma$, which controls the wrong end of the spectrum for separating two sign blocks. To obtain the missing lower bound, take a normalized linear combination of canonical Fourier modes $c_w(k)$. By the CAR it has norm one. Both it and its adjoint have commutator with $H$ bounded uniformly in momentum and volume: their local commutators are odd, of bounded radius and norm because only bounded interaction terms meeting the cell contribute. Apply~\eqref{eq:car} and sum over the fixed orbital count. For example,
\[
 \langle c_w^\dagger\Omega,(H-E_0)c_w^\dagger\Omega\rangle
 =\langle c_w^\dagger\Omega,[H,c_w^\dagger]\Omega\rangle .
\]
The removal expression with the conjugate orbital convention has the same norm bound. Consequently $\int E\,\mathrm dA_\pm\le KI$ for a finite volume-independent $K$. The same argument gives a finite first moment for any fixed local family with bounded Fourier operators. Scalar Cauchy--Schwarz for the positive measure $\mathrm d\nu=w^\dagger\mathrm dA_\pm w$ gives
\begin{equation}\label{eq:eta}
 \left(\int E^{-1}\mathrm d\nu\right)\left(\int E\,\mathrm d\nu\right)
 \ge\left(\int\mathrm d\nu\right)^2\ge\delta^2,\qquad
 P,Q\ge\eta I,\quad\eta=\delta^2/K.
\end{equation}
Ideal addition-only and removal-only copies of $c^\dagger\Omega$ and $c\Omega$ would give
\begin{equation}\label{eq:idealblocks}
 G_*=\diag(-P,Q),\qquad S_*=\diag(I-n,n) .
\end{equation}
The positive subspace is the entire second block, independently of $k$. We use~\eqref{eq:idealblocks} only for comparison. Its formal construction with a global state projector would not be a local probe.

Let $s_0>0$ be an energy scale, $\tau_t(F)=e^{\ii Ht}Fe^{-\ii Ht}$, and define
\begin{equation}\label{eq:filter}
 D_{x,j}=s_0\int_0^\infty
  \frac{\tau_t(c_{x,j})-\tau_{-t}(c_{x,j})}{2\ii\sinh(\pi s_0t/2)}\,\mathrm dt .
\end{equation}
The numerator divided by $2\ii$ has norm at most $\min(Jt,1)$, where $J$ uniformly bounds the local commutator norm. Thus the integral converges in operator norm, also for each restricted local Hamiltonian. No contraction property of a bounded scalar multiplier on the operator algebra is assumed. On a matrix element between energy eigenvectors its multiplier is $\tanh((E_i-E_j)/s_0)$: explicitly $s_0\int_0^\infty\sin(Et)/\sinh(\pi s_0t/2)\,\mathrm dt=\tanh(E/s_0)$. This identity follows by expanding $1/\sinh$ in decaying exponentials and using the logarithmic derivative of the product for $\cosh(E/s_0)$. In particular, for charge removal $D\Omega$ weights $c\Omega$ by $+\tanh(E/s_0)$, whereas for addition $D^\dagger\Omega$ weights $c^\dagger\Omega$ by $-\tanh(E/s_0)$.

Use $a=(c-D)/2$, $b=(c+D)/2$. At a fixed positive excitation energy put $t_E=\tanh(E/s_0)$. The column $v_+=\tfrac12(1+t_E,1-t_E)^{\mathsf T}$ multiplies the addition amplitudes in block space; exchanging its entries gives the removal column $v_-$. Let $e_+,e_-$ denote their ideal coordinate unit vectors. If $E\ge\gamma$ then $|1-t_E|\le\epsilon_{s_0}=2e^{-2\gamma/s_0}$, $\norm{v_\pm}\le1$, and $\norm{v_\pm-e_\pm}\le\epsilon_{s_0}$. In each sector
\[
 -2\epsilon_{s_0} I_2\le v_\pm v_\pm^\dagger-e_\pm e_\pm^\dagger\le2\epsilon_{s_0} I_2.
\]
Tensor this inequality with the positive orbital measure at each energy, integrate, and use $\int\mathrm dA_\pm\le I$, $E\ge\gamma$. In the $(a,b)$ coordinates the deviations from~\eqref{eq:idealblocks} satisfy
\begin{equation}\label{eq:s0}
 \norm{S_{a,b}-S_*}\le4\epsilon_{s_0},\qquad
 \norm{G_{a,b}(0)-G_*}\le4\epsilon_{s_0}/\gamma .
\end{equation}
Choose $s_0$ first so that these two errors are below $\delta/4$ and $\eta/4$. This approximation uses no upper cutoff on the many-body spectrum.

\subsection{A radius independent of volume}
Form $H_{B_R(x)}$ by keeping only interaction terms supported inside the radius-$R$ ball and perform the integral~\eqref{eq:filter} with that restricted dynamics. The resulting $D_{x,j}^{(R)}$ is in a finite local algebra, is odd, has charge $-1$, and is translation covariant. The fermionic Lieb--Robinson bound~\cite[Thm.~3.1(i)]{NSYf} and a restricted-dynamics comparison~\cite{NSYq} give constants independent of the torus and of $x$ such that
\begin{equation}\label{eq:restrict}
 \norm{\tau_t(c_x)-\tau_t^{B_R(x)}(c_x)}\le C e^{-\mu R}(e^{v|t|}-1).
\end{equation}
Indeed the Duhamel comparison integrates commutators of the restricted observable with the omitted interaction. Disjoint outside terms commute with it, since they are even. The crossing terms have support at distance at least $R$ minus the interaction range from $x$. The graded bound on each integrand is at most a constant times its interaction norm times $e^{-\mu_0R}e^{v|u|}$. Summing the boundary terms costs a polynomial in $R$, absorbed by reducing $\mu_0$ to $\mu>0$. Integration over $0\le|u|\le |t|$ yields~\eqref{eq:restrict}. The trivial norm bound 2 is available independently of $t$. This is the usual locality mechanism for time smearing~\cite{BDN}, applied here to a charged odd field.

Split the filter integral at $t_R=\mu R/(2v)$. Before $t_R$, $(e^{vt}-1)\le vt e^{vt_R}$, and $s_0/\sinh(\pi s_0 t/2)\le2/(\pi t)$, so the integral is $O((1+R)e^{-\mu R/2})$. After $t_R$, use the trivial bound and the exponential tail of the kernel, yielding $O_{s_0}(e^{-\pi s_0\mu R/(4v)})$ for large $R$. Thus for fixed $s_0$ there exist $C_{s_0},\alpha_{s_0}>0$ with
\[
 \sup_{x,j,\Lambda}\norm{D_{x,j}-D_{x,j}^{(R)}}\le C_{s_0}e^{-\alpha_{s_0} R}.
\]
Small pointwise error does not by itself imply small Fourier error. The successive truncated differences have radius $r$ and norm $O_{s_0}(e^{-\alpha_{s_0} r})$. Applying Lemma~\ref{lem:shell} gives the required stronger estimate
\begin{equation}\label{eq:tailfaith}
 \sup_{\Lambda,k,j}\norm{D_j(k)-D_j^{(R)}(k)}
 \le C_{s_0}'\sum_{r>R}(1+r)^{d/2}e^{-\alpha_{s_0}r}\longrightarrow0.
\end{equation}
In particular both the full filtered Fourier operators and their truncations are bounded in norm by a common finite constant. Apply the perturbation estimate after Lemma~\ref{lem:shell} in the $(a,b)$ coordinates and choose one finite $R$ for additional errors $<\delta/4$ and $<\eta/4$ in $S$ and $G(0)$ respectively. On tori large enough to contain the ball the new local field is the same finite polynomial in each realization.

The Gram matrix in these coordinates is at least $(\delta/2)I$. The Hermitian $G(0)$ lies within $\eta/2$ of $\diag(-P,Q)$. To see the bundle conclusion without requiring convergence of the ideal filters themselves, join $G(0)$ linearly to $J_0=\diag(-\eta I_m,\eta I_m)$. At parameter $t$ the comparison matrix $(1-t)\diag(-P,Q)+tJ_0$ has gap $\ge\eta$, while the perturbation from it is $\le(1-t)\eta/2$. This bound is uniform in the torus, $k$ and $t$ and therefore passes to the regular limiting fibers of the \emph{finite} probes. The path ends in a fixed full $m$-dimensional positive space. The constant invertible change of coordinates from $(a^{(R)},b^{(R)})$ to $(c,D^{(R)})$ preserves Gram positivity, inertia and bundle class (complex invertible matrices are path connected). In the latter coordinates the canonical block is exactly the original one. Lemma~\ref{lem:causal} proves the remaining assertion of Theorem~\ref{th:faith}.

An on-site split can be exact in a special product ground state. If $P_g$ projects one cell onto its occupied local ground vector of definite charge, then $d=[c,P_g]$ satisfies $d\Omega=c\Omega$ and $d^\dagger\Omega=-c^\dagger\Omega$. Indeed $P_g$ fixes $\Omega$ and kills the two charge-shifted vectors at that cell. As a fixed-endpoint illustration, suppose the inverse propagator of $(c,d)$ has diagonal blocks $zI-h(k)$ and both off-diagonal blocks $\Delta I$, with $\Delta>\sup_k\norm{h(k)}$. In $(c\pm d)/\sqrt 2$ coordinates the two energy matrices are $h(k)\mp\Delta I$. One entire orbital block is occupied, so the full positive bundle is trivial. Yet $G_c(0)=h(\Delta^2 I-h^2)^{-1}$ has the same positive space as $h$ when $h$ is invertible. This last calculation assumes the displayed form of the propagator. It is not a consequence of the local ground vector alone and is not needed for the general theorem.

A first commutator alone is not a substitute for the bounded filter. For a scalar canonical spectral measure $\sum_j w_j\delta_{e_j}$ the pair $(c,[H,c])$ has at zero frequency the matrix with diagonal $-\sum_j w_j/e_j$, $-\sum_j w_je_j$ and off-diagonal $1$. At energies $1,100,-1$ with weights $0.495,0.495,0.01$ its eigenvalues are approximately $-50.0052$ and $-0.46975$. This elementary positive measure rules out an argument for opposite signs using only this commutator and spectral positivity.

\section{Counting the required companions}\label{sec:count}
\begin{proposition}[One added field]\label{prop:one}
Let $g=G_c(0)$ and $H=G_{c,d}(0)$ be continuous, invertible Hermitian matrix families over $\TT^2$ with $g$ a principal block. If $d$ has just one entry, $\Ch(H)=\Ch(g)$.
\end{proposition}
\begin{proof}
For any number of added fields write
\[
 H=\begin{pmatrix}g&B\\ B^\dagger&D\end{pmatrix},\qquad
 Z=D-B^\dagger g^{-1}B .
\]
The path of triangular matrices with diagonal blocks $I,I$, upper right block $-t g^{-1}B$ and lower left block zero is invertible from $t=0$ to $1$. Congruence along it joins $H$ through invertibles to $\diag(g,Z)$. Therefore
\begin{equation}\label{eq:schur}
 \Ch(H)=\Ch(g)+\Ch(Z).
\end{equation}
For one companion $Z$ is a real nowhere-zero scalar on a connected base. Its positive bundle is zero or the constant scalar line.
\end{proof}

\begin{theorem}[Compression to two companions]\label{th:two}
Under Theorem~\ref{th:faith} in $d=2$, suppose $g=G_c(0)$ is invertible. If $\Ch(g)\ne0$, exactly two additional strictly local charge-minus-one fields are necessary and sufficient to obtain a zero enlarged Green Chern number, with positive Gram and no imaginary-axis zero. More generally, if the positive and negative inertias of $g$ are both at least two, two such fields suffice for any prescribed enlarged Chern integer.
\end{theorem}
\begin{proof}
Let $(p,q)$ be the positive and negative inertias of $g$. If $\Ch(g)\ne0$ both are positive since the zero and full ambient bundles are trivial. Use all $m$ finite companions provided by Theorem~\ref{th:faith} to form $H$. It has inertia $(m,m)$ and $\Ch(H)=0$. Its Schur complement $Z$ has inertia $(q,p)$ by the triangular congruence. In the erasure case or under the stated two-rank condition, both sign bundles of $Z$ have positive rank, and their Chern classes sum to zero. By~\eqref{eq:schur}, the former has integer $-\Ch(g)$.

Over a two-dimensional torus any complex rank-$r$ bundle with $r\ge1$ splits as $r-1$ trivial lines and a single determinant line. Indeed for $r\ge2$ the unit sphere fiber $S^{2r-1}$ is connected and simply connected, so a section extends over each cell up to dimension two. Split off that line orthogonally and repeat. The remaining line is classified by its first Chern class~\cite{Hatch}. Choose lines $L_\pm\subset\mathcal E_\pm(Z)$ carrying the corresponding full Chern classes. Then $F=L_+\oplus L_-$ is itself trivial by the rank-two case. Let $W(k)$ be the continuous orthonormal two-column matrix of a global frame of $F$ in the companion index space $\CC^m$, not a separate frame of either line.

Compress \emph{only} the companion fields to $W^\dagger d$, leaving $c$ untouched. The shortened Schur matrix is $W^\dagger ZW$. Restricted to $L_+\oplus L_-$ its form has no mixed entries since $Z$ preserves its positive and negative spectral spaces. It is positive on the first line and negative on the second, so it contributes precisely $-\Ch(g)$. The full Gram is positive since the compression has full row rank. Before strict localization the two new matrices therefore have uniform gaps by compactness. Approximate $W$ uniformly by a finite matrix of Laurent polynomials $W_L$. The compressed Gram and zero-frequency matrices depend continuously in norm on this multiplier. A sufficiently close approximation preserves positivity, invertibility and the Green Chern number by straight-line gap stability. No smooth frame for an individual Chern line is being approximated. Each component of $W_L^\dagger d$ is now a finite linear combination of translated finite-support probes. Lemma~\ref{lem:causal} gives all other frequencies. Proposition~\ref{prop:one} proves necessity if the desired change is nonzero.

For the last assertion, a bundle $E$ of rank $r\ge2$ on $\TT^2$ contains a line of any designated class $a$. In fact the bundle $L_a\oplus L_{c_1(E)-a}\oplus\underline{\CC}^{r-2}$ has the same rank and determinant as $E$, which by the splitting just proved classifies it. Choose lines of integers $T-\Ch(g)$ and its negative in the two sign bundles of $Z$. Their sum has trivial determinant and the preceding compression now gives $T$. We do not need or assert this extra selectable-class argument if one sign rank is one.
\end{proof}

\clearpage
\section{Finite controls and limits of the constructions}\label{sec:checks}
The following calculations test different steps of the proofs. An eigenvalue minimum below always refers to the stated finite ring or mesh. In particular none of the listed radii certifies a continuum truncation radius.

\paragraph{An interacting ring.}
Take eight spinless sites with periodic boundary conditions, hopping $-t_x(c_x^\dagger c_{x+1}+\mathrm{h.c.})$ alternating between $t_x=0.6$ and $1.4$, and interaction $0.8(n_x-1/2)(n_{x+1}-1/2)$. Diagonalization in the $2^8$-dimensional Fock space gives ground charge four, measured charge gap $1.10182049$, occupation margin $0.0021108434$, and maximum of the first-moment matrix norms $2.46471060$. Thus~\eqref{eq:eta} gives $1.8078\times10^{-6}$. At $s_0=0.12748620$, diagonalize the restricted Hamiltonian in each ball and multiply each matrix element of the electron annihilator in that basis by $\tanh((E_i-E_j)/s_0)$. Evaluate both spectral forms in the full-ring ground state. The list uses the $a,b$ coordinates of Section~\ref{sec:interact}, so the numerical gaps in Figure~\ref{fig:ring} are not eigenvalue claims in the rescaled $c,D$ coordinates. Radius zero has $D^{(0)}=0$ and hence eight Gram null directions; the measured minimum absolute eigenvalue of $G(0)$ there was $3.58\times10^{-18}$. Radius one already gives full rank; radius four covers the entire ring. The lowest energies in the $N=3$ and $N=5$ blocks each lie $1.10182049$ above the lowest $N=4$ energy. These last two gaps come from a separate calculation in fixed charge sectors, not from charge expectations of full-space eigenvectors. The ring supplies no two-dimensional Chern-number test.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/interacting-ring.pdf}
\caption{What changes when the filter first reaches a neighbor on the eight-site ring. (a) Counts of negative (blue), positive (tan), and numerically zero (hatched) eigenvalues of $G(0)$ at threshold $10^{-9}$. Signs on the labels identify the sectors, not signed counts. The eight null directions at $R=0$ disappear at $R=1$. (b) For the full-rank radii, the Green gap $\min|\lambda(G(0))|$ and the Gram minimum $\lambda_{\min}(S)$ are shown as percentages of their respective $R=1$ values, $4.31\times10^{-4}$ and $0.002957$. Neither margin increases monotonically with radius. The two series are offset slightly in $R$ for legibility.}\label{fig:ring}
\end{figure}

\paragraph{Flat poles.}
For $\Delta=1$, $\varepsilon=1/4$, the $16$-state on-site algebra gives exactly vanishing canonical/cubic cross terms. Direct Lehmann evaluation at sampled momenta and four imaginary frequencies agreed with~\eqref{eq:flat} within $2.8\times10^{-16}$ per tested entry. Analytically the probe zero-frequency gap is at least $1/3$ and its Gram lower bound is $2.125$. Determinants of nearest-neighbor positive-frame overlaps give discrete Chern integers by the oriented plaquette prescription of Fukui, Hatsugai and Suzuki~\cite{FHS}. For $\ell=0,\pm1,\pm2,\pm3,\pm5$ both $41^2$ and $81^2$ meshes reproduce $\ell$ for the probe matrix, the full retained matrix and the whitened probe block, within floating-point error. At $|\ell|=5$ the maximum absolute plaquette angle decreases from $0.0619$ to $0.0152$ radians. For a fixed stack of the atomic insulator and $h_1$, the $61^2$ calculation gives canonical Chern $-1$ and total $0$, consistent with the analytic probe contribution $+1$. The degree calculation following~\eqref{eq:target}--\eqref{eq:btarget}, rather than mesh quantization, covers arbitrary $\ell$.

\paragraph{Unstacked two-band insulator.}
Take the physical Bloch Hamiltonian $h_1$, choose the first orbital and $s=(1,0)$ in~\eqref{eq:seeds}, and take $E_*=1$, $\varepsilon=1/4$, $\ell=1$. With normalized discrete sums in~\eqref{eq:pair}--\eqref{eq:Y}, the minima of $(w_+,w_-)$ were $(0.01885,0.49777)$ on the $11^2$ grid and $(0.01834,0.49690)$ on the $17^2$ grid. The corresponding minimum eigenvalues of $(X,Y)$ were $(0.002083,0.029539)$ and $(0.002065,0.029517)$. On the latter mesh the discrete right sides of~\eqref{eq:gap3} give eigenvalue bounds $0.0005225$ and $0.014154$. For both meshes the normalized $G_d(0)$ agrees with $h_1$ to Frobenius norm less than $3.9\times10^{-15}$. The minimum ideal probe Gram eigenvalue on the $17^2$ grid is $8.29506$. The canonical, added and total integers are $-1,+1,0$.

As a separate test on the $17^2$ mesh, Fourier truncate the projectors and the combined mixing kernels to square radius $L$. Wick order the resulting cubic operators against the physical Slater state, which removes their one-defect contractions. Recompute the two three-defect spectral forms from their antisymmetric amplitudes, including contributions of both truncated seed families to each charge sector. Table~\ref{tab:trunc} shows the minimum absolute eigenvalue and the maximum Frobenius residual against $h_1$, rather than only the lattice Chern integer. Each shortened probe block had one eigenvalue of each sign and gave Chern $+1$ (total $0$). The mixing coefficients in this test were computed on the grid. The larger support bound wraps around its torus.

\begin{table}[htbp]\centering
\caption{Two cubic probes, no spectator orbitals. Square radii are measured in cells. All extrema refer to the same $17\times17$ grid.}\label{tab:trunc}
\begin{tabular}{rcccc}
\toprule
$L$ & Support bound & $\min|\lambda(G_d(0))|$ & $\min\lambda(S_d)$ & $\max\norm{G_d(0)-h_1}_{\rm F}$\\
\midrule
1 & 3 & 0.849606 & 8.08662 & 0.200209\\
2 & 5 & 0.967261 & 8.27348 & 0.040116\\
3 & 7 & 0.995683 & 8.29155 & 0.004833\\
4 & 9 & 0.999262 & 8.29437 & 0.000842\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What the hypotheses exclude.}
The integer is selected by the probes, not measured as an adjustable property of the occupied band. Its prescribed value can require increasing range, and neither the filtering proof nor the cubic proof gives an efficient radius bound uniform over interactions, gaps or targets. The faithful-density condition is not automatic in an interacting insulator. Exact purity invalidates the canonical channel-separation construction. In free two-band Chern systems this difficulty is overcome by a specific three-excitation sector, not by making the canonical density faithful. At the opposite extreme, in the empty vacuum a charge-raising adjoint can reach only the one-particle sector and the removal actions vanish. At fixed momentum that sector is already spanned by the canonical fields. No strictly positive enlarged Gram of larger dimension can result. The full-band case is dual. Thus a rank-independent completion theorem for general interacting systems does not follow. Additional spatial symmetries, real bundle structures, gapless systems and finite temperature are outside these results.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. Gemini Neon High provided a final manuscript critique. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}